\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,booktabs,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{173B5D}
\definecolor{action}{HTML}{00685F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=action,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Energy Conservation on Overlapping Bonds and the Complex Quantum State Space},pdfsubject={Mixed energy rates, marginal dynamics and product probabilities},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\Herm}{\operatorname{Herm}}

\newcommand{\fg}{\mathfrak g}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\tr}{\operatorname{tr}}

\title{\vspace{-1.6em}\bfseries Energy Conservation on Overlapping Bonds\\[.15em] and the Complex Quantum State Space}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small Correspondence\enspace\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.2em}

\begin{abstract}
For two interactions sharing a particle, additivity of energies
and generators converts conservation in three configurations into
a comparison of two cross rates. We study this comparison without
local tomography. The particles are identical finite systems. One
interaction is reversible on its isolated pair, with setting-dependent
marginal velocities acting jointly irreducibly on state differences.
If its energy has a nonzero two-body part, comparing two copies in
all endpoint roles selects a complex density-matrix state space.
The comparison uses arbitrary inputs on one pair and an independent
third particle. The energy slices need not span. In order five the
same energy and first product response allow every nonpositive
log-determinant curvature. With spanning slices and pairwise comparisons
throughout a reversible family, we obtain one nonzero energy-to-time
conversion factor and exactly the quantum state images under product
readout at every finite width. Continuity of the selected interaction
as a semigroup with one idle particle ensures that the actual
generator of each tested interaction acts on product data for
every pair input by the corresponding commutator.
A discontinuous extension shows why that last inference needs care.
\end{abstract}
{\small\noindent\textbf{Keywords}\enspace energy conservation, quantum reconstruction,
Jordan algebras, local tomography\par}

\section{What can two overlapping interactions determine?}

A measured energy and a generator have different experimental
definitions. Even for matrices, conservation of an observable $H$
allows motion within its eigenspaces. A second interaction meeting
the first at one particle tests this freedom. Let $H,K$ be the
energy rows and $L,M$ the generators on the same three particles.
Suppose the separate and combined initial energy rates vanish,
with both energies and generators additive in the combined system.
Then
\begin{equation}\label{eq:mixed}
   0=(H+K)(L+M)-HL-KM=HM+KL .
\end{equation}
Here $HM$ is the rate of change of the first energy under the
second interaction, and $KL$ is the converse rate. Each of the
two interactions can present either endpoint to the shared particle.

\paragraph{What the comparison fixes.}
One product coupling can meet the hypotheses, as the example
$X\otimes Z$ in Section~\ref{sec:field} illustrates. Two copies
then determine the geometry of a single particle. Even the full
comparison on correlated pair inputs can leave the second derivative
of the product response undetermined. If the energy slices span,
the comparison identifies the marginal dynamics. The central
difficulty is to recover joint probabilities when a pair can carry
information inaccessible to every product measurement.

\paragraph{Conservation and dynamical correspondences.}
Barnum, M\"uller and Ududec \cite[Definition~30 and Theorem~31]{energy}
use an injective assignment from generators to observables together
with single-system postulates. Branford, Dahlsten and Garner
\cite{branford} study requirements for Hamiltonians beyond quantum
theory. Giannelli and Chiribella \cite{collision} derive a duality
from a universal collision model stationary at equilibrium.
They too allow failure of local tomography. Our data are a specified
pair energy and comparisons on three particles. The field argument
does not require an assignment on a whole Lie algebra or a universal
collision model.

Antisymmetry of the action of one observable on another already
appears in dynamical correspondences \cite[Lemma~6]{niest}.
Steinberg, Nguyen and Kleinmann \cite[Sec.~II and Theorem~2]{snk}
treat linear relations between observables and generators, including
the possibility of several generators for one observable. They
classify commuting maps on all complex Hermitian matrices. Their
Theorem~5 also gives a quaternionic obstruction in orders above
two. Under full calibration our comparisons produce just such a
relation on one particle. The classification alone leaves the
evolution of correlations open. Related questions about a common
scale and complex orientation occur in Hamilton algebras
\cite{sahoo}, in Kapustin's axioms for observables
\cite[Corollary~4.4]{kapustin}, and in Schmidt's treatment of
quantum orientation \cite{schmidt}. Our scale refers to a tested
family of interactions.

\paragraph{Composition and product statistics.}
De la Torre et al.\ \cite[Theorem~2]{localstructure} used interactions
on overlapping pairs of qubits to test consistency of a complex
orientation. Jordan models have also been studied both with local
tomography \cite{bw} and with a Jordan composite \cite{bgwj}.
Here the single-particle cone is unknown, and we impose no Jordan
product on the pair. Product statistics define a projection, as in
the locally tomographic shadows of Barnum, Graydon and Wilce
\cite[Lemma~2]{shadow}. A linear process defines a map on the image
exactly when it preserves the projection kernel. We prove when
our experiments force this invariance and identify the induced
map. The distinction matters in theories with additional joint
coordinates \cite{latent,hidden}.

\paragraph{Relation to other work of the author.}
The reduction to a symmetric cone uses techniques of
\cite{orbit,curvature}. We give the needed arguments, including
a variant of the conditional probe construction of
\cite[Sec.~5]{curvature}. The comparison of two marginal losses
in \cite[Sec.~4]{replace} supplies the equality argument in the
appendix. That work tests physical replacement or independent
recovery. Here the data come from overlapping energies.
The reconstruction in \cite{contact} combines a joint fluctuation
test with returned settings and preparation spanning to obtain
exact instruments under its hypotheses. Our composite conclusion
concerns the image of the state space under product readout.
The partial set of conserved rows, the spectral argument on an
auxiliary cone, and the passage from marginal commutators to all
product rows are central to the present results.

\section{Experiments and statements}\label{sec:tests}
\subsection{States, preparations and readout}

We use the following assumptions on a finite-dimensional causal
operational theory (cf.\ \cite[Appendix~A]{nak}). For a type $X$,
$C_X$ is a closed pointed generating cone in $V_X$, $u_X$ is the
unique deterministic effect and $\Omega_X=\{x\in C_X:u_Xx=1\}$
is a compact spanning base. This includes composite types. Every
point of the base is preparable. The branches of a finite instrument
act by positive linear maps whose sum preserves mass. Effects
are branches with trivial output. Physical effects separate states,
span the dual and admit complementary outcomes.

One may discard, randomize, group outcomes, condition on earlier
results, and compose finitely many operations in sequence or in
parallel. Parallel composition is bilinear on events and respects
interchange. Independent experiments have factorized probabilities,
$u_{XY}=u_X\otimes u_Y$, and regrouping and permutation act by
natural reversible identifications. We call a physically available
branch an actual event. Its actions with every untouched reference
are part of its specification. Equality on the isolated input alone
may be weaker than equality of events. A limit of isolated matrix
actions need not be actual.

For a nontrivial elementary type $A$ (a wire), write
$V=V_A$, $n=\dim V$, $W=\ker u$ for $u=u_A$, and $V_j=V_{A^j}$.
The affine centroid $\omega$ of $\Omega_A$ is interior in the
base and fixed by all its affine automorphisms. The span of
independent preparations and the coordinates accessible to
product tests are related by
\[
       V\otimes_{\R}V\xrightarrow{\ i\ }V_2
                   \xrightarrow{\ \pi\ } V\otimes_{\R}V,
             \qquad \pi i=I.
\]
Indeed, any joint test evaluated with one input fixed is an
effect on the other input. Separation by joint tests therefore
makes the independent preparation map bilinear in the state
vectors. Conversely a product test on a fixed state is bilinear
in the outcome rows, by conditioning on either outcome first.
This gives $\pi$, and the identity follows by factorization.
We write $\pi_j$ for product readout on $j$ wires. We allow a
nonzero hidden kernel $\ker\pi$, so even complete knowledge of
product statistics can leave joint outcomes undetermined.

\paragraph{Isolated contact assumptions.}
An ordered pair admits an actual channel $T_t$ for every $t\ge0$.
Its actions on the isolated pair form a continuous semigroup
from the identity with $T_t\Omega_{AA}=\Omega_{AA}$.
Thus on $V_2$ we have $T_t=e^{tL}$. We do not require the inverse
to be actual. Set
\[
 R(t)=\pi T_t i,\qquad A_0=R'(0)=\pi Li,\qquad F_2=R''(0)=\pi L^2 i .
\]
On normalized inputs, holding one particle fixed as a setting
gives the marginal velocities
\[
     D_yx=(\id\otimes u) A_0(x\otimes y),\qquad
     E_xy=(u\otimes\id) A_0(x\otimes y).
\]
Extend these formulas linearly in each argument. On $W$, the
restrictions of all $D_y,E_x$ for normalized $y,x$ have no
common proper nonzero real invariant subspace. At least one of
these two families varies on $W$ with its setting. The isolated
assumptions comprise these two requirements and the isolated
channel assumptions above. Continuity on extensions is separate.

For each wire use a basis of normalized states and another basis
of physical rows. Their products give a square probability table
$C(t)=B R(t) B'$ with invertible basis matrices $B,B'$.
Following the determinant-ratio method of \cite{ratio}, put
\begin{equation}\label{eq:det}
  \ell(t)=\log\left|\frac{\det C(t)}{\det C(0)}\right|
        =\log|\det R(t)|,\qquad
  \ell''(0)=\Tr(F_2-A_0^2).
\end{equation}
Here $R(0)=I$. Differentiating the log determinant near zero
gives the curvature formula, with $\Tr$
the real operator trace. We also use $\Tr$ for matrix trace.
We call $\ell''(0)$ the curvature. Experimental derivatives
at zero are taken from the right. The identity
$F_2-A_0^2=\pi L(I-i\pi)Li$ shows where coordinates outside
the preparation span enter the curvature.

\subsection{Comparing bonds at a shared site}

A bond is an ordered interaction with an energy row on its pair,
\begin{equation}\label{eq:potential}
        H=\widehat H\pi,\qquad \widehat H=\sum_\nu f_\nu\otimes g_\nu .
\end{equation}
Scores are real linear combinations of outcomes. Different terms
may use different tests. The equality specifies the energy even
on correlated states. A score on a larger system includes discard
on unused sites. We assume additivity of both generators and
energy rows when inferring \eqref{eq:mixed} from conservation.
The theorems use the mixed rate directly. Recovering conservation
of the sum from it also uses the two separate conservation laws.
The required rates only need to exist on the specified inputs. A common
background cancels by including the configuration with neither
bond and taking a mixed difference of all four initial rates.
No switching process during an evolution is needed.

Put the first bond on $12$ and the other on $13$, writing the
common site first for the moment. For an outer setting $b$ at $3$
the second bond has slice and slope
\[
 a_b(x)=K i(x\otimes b),\qquad
 D_b^M x=(\id\otimes u)\pi M i(x\otimes b).
\]
The \emph{full mixed test} requires cancellation of the two cross
rates on every state $z$ of $12$ with an independent $b$ at $3$.
It includes states indistinguishable from one another by product
readout. Discard and disjoint conditioning determine both rates
even when the placed channels have no generator on the full triple. More explicitly, the
term $K_{13}L_{12}$ on this input is $(a_b\otimes u)\pi Lz$. To
evaluate $H_{12}M_{13}$, condition first on $g_\nu$ at site $2$.
The input at $1$ becomes $(\id\otimes g_\nu)\pi z$.
Thus the full test is exactly the following identity of rows,
\begin{equation}\label{eq:rates}
 (a_b\otimes u)\pi L
       =-\sum_\nu (f_\nu D_b^M\otimes g_\nu)\pi .
\end{equation}
This derivation uses linear extension from physical outcomes. Equation~\eqref{eq:rates} also defines
the comparison directly from isolated rates if a joint generator
on the triple is unavailable. Each bond can present either endpoint
to the shared site. In particular site $2$ can be the shared one.
For different bonds, the two orders of comparison allow the
correlated input on different pairs. Throughout, \emph{full}
refers to \eqref{eq:rates} in the indicated roles. The third
particle remains independent. On three independent inputs the
same equation only constrains its restriction to $\im i$.

\begin{theorem}[One bond determines the elementary field]\label{thm:field}
Let the selected bond satisfy the isolated assumptions and have
energy \eqref{eq:potential} with
\begin{equation}\label{eq:mixedenergy}
             \widehat H|_{W\otimes W}\ne0 .
\end{equation}
Suppose the full mixed test holds for two copies in all four
choices of endpoints. Then the elementary normalized state space is
affinely isomorphic to the complex density matrices of order $d\ge2$.
\end{theorem}

Condition \eqref{eq:mixedenergy} is equivalent to a nonzero difference
$\widehat H((x-x')\otimes(y-y'))$ for some normalized inputs.
One-particle terms of any size are allowed. There is no lower
bound on the number of independent slices beyond what this
condition entails.

\begin{theorem}[A calibrated family]\label{thm:scale}
Use a finite family of bonds with energies \eqref{eq:potential},
each a continuous reversible semigroup on its isolated pair.
Require the full mixed test for every ordered pair of members,
including copies, in all endpoint roles. One selected member
satisfies the two slope conditions. The energy slices from both
ends of the family, together with $u$, span $V^*$.

\emph{(i) Product preparations and state images.}
In common complex matrix coordinates on identical wires there is
a single $\lambda\in\R\setminus\{0\}$ such that
\[
 \pi L_\alpha i(X)=-\ii\lambda[\widehat H_\alpha,X]
     \qquad(X\in V\otimes_{\R}V)
\]
for every member $\alpha$, where $\widehat H_\alpha$ is the
trace-dual matrix of its potential. For each $j\ge1$ the image
of $\Omega_{A^j}$ under product readout $\pi_j$ is exactly the
set of density matrices of order $d^j$.

\emph{(ii) Actual evolution on all inputs.}
Suppose in addition that the actual channels of the selected
member with one idle wire form a continuous semigroup from the
identity on the triple. Then for every member and every $z\in V_2$,
\begin{equation}\label{eq:hamiltonian}
    \boxed{\displaystyle
    \pi L_\alpha z=-\ii\lambda[\widehat H_\alpha,\pi z].}
\end{equation}
Consequently the actual motion descends to unitary conjugation
on the product data and $\ell_\alpha(t)=0$ at all times.
\end{theorem}

Part (i) concerns an image of states and a derivative on
$\im i$. It does not identify the velocity at every state having
the same product data (Proposition~\ref{ex:jump}).
The second theorem needs no separate condition \eqref{eq:mixedenergy}.
It follows for the selected member from the assumptions. There is
no assertion that product readout is injective, that every operation
has a quantum implementation, or that a value of $\lambda$ is fixed
independently of units. Simultaneous complex conjugation on all wires
reverses its sign.

\paragraph{Plan.}
Section~\ref{sec:localgeometry} obtains the local cone and an auxiliary
pair on which local filters act invertibly. Section~\ref{sec:field}
proves Theorem~\ref{thm:field}. Section~\ref{sec:dark} shows
why it leaves the curvature undetermined. Sections~\ref{sec:graph}--\ref{sec:all}
prove Theorem~\ref{thm:scale}. Appendix~\ref{sec:pulse} gives
a weaker test for the field and curvature when spanning is available.

\section{The local cone and the pair used in the proof}\label{sec:localgeometry}
\subsection{From marginal motion to a simple Jordan algebra}

Here only the isolated assumptions are used. Let $C=C_A$.
All closures of matrices below are finite-dimensional. A rescaled
event is a nonnegative multiple of a physical branch. Its use in
a limit makes no claim about the probability of implementing that
limit.

\begin{lemma}[Local geometry]\label{lem:localgeometry}
There are coordinates of a simple Euclidean Jordan algebra on $V$
in which $C$ is the cone of squares, $u=\tr_J$ is the Jordan trace
and $\omega=e/r$, with $e$ the identity and $r$ the rank. All
marginal slopes are derivations. Every element of the connected
cone group, as well as its inverse, is a limit of rescaled isolated
events. Every positive row is a limit of rescaled outcomes.

For $g,h$ in the connected Jordan automorphism group $K_{\rm loc}$
there is a positive mass-preserving map $Y$ on the pair with
\begin{equation}\label{eq:rotationlift}
             Yi=i(g\otimes h),\qquad \pi Y=(g\otimes h)\pi .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The available local Lie algebra.}
The automorphism group of a compact spanning base is compact,
by boundedness on a basis and passage to limits of inverse pairs.
Consequently recurrence puts $T_{-t}$ in the closure of positive
powers of $T_t$ on the isolated pair. Repeating a contact of
duration $s/k$ with a fresh setting $p$ and discarding it gives
the Euler limit $e^{sD_p}$ on the other wire. Both signs of $s$
are allowed in closure, and the construction also gives $e^{sE_p}$.
These flows generate, after closure, a compact connected group
$K_*$ fixing $\omega$ and irreducible on $W$. In particular
$\dim W>1$, since connected compact actions on a real line are
trivial and the slopes vary.

Let $\mathcal Q$ be the closure of rescaled isolated one-wire events.
The identity component $G$ of the relatively closed matrix group
$\{g\in{\rm GL}(V):g,g^{-1}\in\mathcal Q\}$ contains $K_*$
and the positive scalings. Write $\fg=\operatorname{Lie}G$.
For an interior setting $p$ and a nonzero physical outcome $f$,
conditioning the first wire and dividing by $f(p)$ gives
\[
 I+\frac{t}{f(p)}X_{f,p}+O(t^2),\qquad
 X_{f,p}v=(f\otimes\id)A_0(p\otimes v).
\]
The same two-sided Euler limit puts $X_{f,p}$ in $\fg$
\cite{orbit}. Extend by linearity to all $p,f$. Slicing either
wire gives $A_0\in\fg\otimes\fg$ by intersection of the two
tensor subspaces imposing the separate Lie algebra conditions.

\emph{Open orbits.}
After interchanging roles if necessary there are $x,y\in W$
with $D_y x\ne0$. Choose $f$ with $uX_{f,x}y=fD_yx\ne0$.
The $K_*$-invariant space $u\fg$ contains $u$ and restricts
onto $W^*$ by irreducibility. Thus $uG$ is open in the dual
interior. It is also relatively closed there. If $ug_j$ converges
to an interior row, then eventually $a u\le ug_j\le b u$ for
some $0<a<b$. The upper bound controls $g_j$ on a normalized
basis, and $ug_j^{-1}\le u/a$ controls the inverses. A limit
of inverse pairs belongs to the group. Hence $uG=\operatorname{int}C^*$.
Discard after the approximating maps and take closures to obtain
all positive rows. Contraction by such a row on any joint input
is positive by continuity, since testing the remaining systems
first determines each coordinate of the conditional state.

For $x\in\operatorname{int}C$, use Lebesgue measure on the dual
to define $b(x)=-d_x\log\int_{C^*}e^{-a(x)}\,da$.
Local exponential domination justifies differentiation. The row
$b(x)$ is an interior mean, and the Hessian of the log integral
is a positive definite covariance. Thus $b$ is injective.
Changing variables gives $b(gx)=b(x)g^{-1}$, so transitivity on
interior rows implies transitivity on interior vectors.

\emph{Self-duality.}
The two inequivalent irreducible $K_*$-summands $\R\omega,W$
are the only possible proper nonzero invariant subspaces for $G$.
The open primal and dual orbits exclude them. A commuting real
map is scalar on $\R\omega$, hence everywhere by invariance of
that eigenspace. The complexification is irreducible, since a
proper invariant complex subspace and its conjugate would be
complementary by real irreducibility and would give a commuting
real complex structure. Connectedness gives Lie algebra
irreducibility as well.

For clarity, the solvable radical of the complexified algebra
acts by scalars. Triangularize it by Lie's theorem. Its finite
multiset of diagonal weights is invariant under $G$ by characteristic
polynomials, hence fixed pointwise by connectedness. The bracket
with the radical is therefore a strictly upper triangular ideal.
Its common kernel is nonzero and invariant. The ideal vanishes,
and Schur's lemma gives the assertion. Thus $\fg$ is the sum of
$\R I$ and a semisimple algebra.

Choose a Cartan decomposition of the latter with compact part
containing $\operatorname{Lie} K_*$, using the maximal compact
subgroup theorem in the adjoint group \cite[Theorem~44.15]{etingof}.
The compact generators have trace zero and hence lie in the
semisimple summand. The adjoint image of $K_*$ is compact.
For compact and noncompact
parts $\mathfrak l,\mathfrak p$, average a Hermitian form over
the simply connected compact group for
$\mathfrak l+\ii\mathfrak p$ \cite{knapp}. The real part on $V$
makes $\mathfrak l$ skew-adjoint and $\mathfrak p$ self-adjoint.
Then $\fg$ and $G$ are adjoint-stable. The vector representing $u$
is fixed by $K_*$ and is a positive multiple of $\omega$. The
two interior orbits agree under metric duality, which proves
self-duality after taking closures.

\emph{Trace and filters.}
By the symmetric cone theorem \cite[Chapters III--V]{fk} this is a
Euclidean Jordan cone. The orthogonal cone group fixes $\omega$,
since its average of $\omega$ is interior and $K_*$-fixed, hence
a multiple of $\omega$. Use that ray for the identity. The
connected group $K_*$ preserves each simple factor, so multiple
identities would contradict its one-dimensional fixed space.
The algebra is simple. The associative metric is proportional
to the trace metric, and we normalize the identity to $e=r\omega$.
The Jordan trace and $u$ are both $K_*$-invariant and agree on
$e$, so $u=\tr_J$. Use the inner product
$\langle x,y\rangle=\tr_J(x\circ y)$.

In the cone Lie algebra the skew part consists of derivations
$\mathfrak k$ and the self-adjoint part consists of the
multiplications $J_s x=s\circ x$. Evaluation of $\fg$ at $e$ is
onto by transitivity. Since derivations kill $e$ and $\fg$ is
adjoint-stable, all $J_s$ belong to $\fg$. Their brackets span
$\mathfrak k$. Indeed if $D\in\mathfrak k$ is orthogonal to all
brackets then
\[
 0=\Tr(D[J_s,J_t])=\Tr([D,J_s]J_t)=\Tr(J_{Ds}J_t).
\]
Set $t=Ds$ to get $Ds=0$ for every $s$. Thus $G$ is the full
connected cone group and the slopes, which preserve the trace,
are derivations.

For approximants $g_j\to g$ applied with an idle wire, the mass
of the output on $z$ is $ug_j z_A$, where $z_A$ is its marginal.
Boundedness on a normalized basis and positivity give a convergent
subsequence of extensions. Independence at the input and disjoint
conditioning at the output give \eqref{eq:rotationlift} with
$h=I$. Compose the separate limits for the two sites.
\end{proof}

\begin{lemma}[The two marginal responses]\label{lem:form}
For an orthonormal basis $(s_j)_{j=1}^{n-1}$ of $W=e^\perp$,
there are derivations $H_j,K_j$ for $0\le j<n$ such that
\begin{equation}\label{eq:form}
 A_0=H_0\otimes I+I\otimes K_0+
      \sum_{j=1}^{n-1}(H_j\otimes J_{s_j}+J_{s_j}\otimes K_j)+S,
       \quad S\in\mathfrak k\otimes\mathfrak k .
\end{equation}
The two marginal families determine all the displayed derivations.
At least one $H_j$ or $K_j$ with $j>0$ is nonzero, and $\ell'(0)=0$.
\end{lemma}
\begin{proof}
Use $A_0\in\fg\otimes\fg$ from Lemma~\ref{lem:localgeometry}.
The map $X\mapsto uX$ has kernel $\mathfrak k$ on
$\fg=\mathfrak k\oplus J_V$ and identifies $J_V$ with $V^*$,
since $uJ_s=\langle s,\cdot\rangle$. The equation
$(u\otimes u)A_0=0$ eliminates the double multiplication term.
Expanding the others in $J_e=I$ and the $J_{s_j}$ gives
\eqref{eq:form}. In particular
\[
 D_y=u(y)H_0+\sum_j\langle s_j,y\rangle H_j,\qquad
 E_x=u(x)K_0+\sum_j\langle s_j,x\rangle K_j.
\]
One can read off the coefficients at $\omega$ and the $s_j$.
Variation excludes their simultaneous vanishing for $j>0$.
All tensor terms have a skew factor, so $\Tr A_0=0$.
\end{proof}

\subsection{A pair on which the local cone groups act}\label{sec:aux}

The isolated approximation of a local filter need not have an
invertible limit on a pair. We first construct a smaller space
where this difficulty disappears. We return to the original pair
in Section~\ref{sec:all}.

\begin{lemma}[Compression and simultaneous lifts]\label{lem:aux}
Let $\mathcal Q_2$ be the closure on the isolated pair of
nonnegative multiples of actual pair events from $A^2$ to $A^2$.
There is a positive idempotent $P\in\mathcal Q_2$ such that $Pi=i$
and $\pi P=\pi$. Put $U=\im P$, $\mathcal C=U\cap C_{AA}$ and
$m=(u\otimes u)\pi|_U$. For any generator $L'$ of normalized
pair automorphisms, $L'_U=PL'|_U$ generates normalized automorphisms
of $\mathcal C$ and $\pi L'_U i=\pi L'i$.

The two one-site cone Lie algebras have commuting lifts to the
cone Lie algebra of $\mathcal C$. For $X$ on the first site,
\[
 \widehat X i=i(X\otimes I),\qquad
 \pi\widehat X=(X\otimes I)\pi|_U,\qquad \widehat I=I_U ,
\]
and likewise on the second. The lifts of derivations preserve mass
infinitesimally. The lifts of Jordan multiplications are diagonalizable
over $\R$.
\end{lemma}
\begin{proof}
Within $\mathcal Q_2$ take all maps $Y$ satisfying
\eqref{eq:rotationlift} for some $g,h\in K_{\rm loc}$.
By Lemma~\ref{lem:localgeometry} each product rotation occurs,
since the two separate approximations use actual events with
an idle wire. This is a compact semigroup. Indeed $\mathcal Q_2$
is closed under composition, the rotation parameter set is compact
and these maps preserve a compact spanning base. Take a member of
minimum rank. A subsequence of its positive powers converges to an
idempotent $P$ of that rank. Indeed bounded powers exclude nontrivial
Jordan blocks on the unit circle, the peripheral eigenvalues return
simultaneously to one along a subsequence, and the other blocks
decay. The induced product rotation is an invertible idempotent,
hence the identity. This proves the assertions about $Pi,\pi P$.

The cone $\mathcal C=P C_{AA}$ spans $U$ and has compact base for
$m$. The maps $PY|_U$ form a compact group. Minimum rank applied
to $PYP$ gives invertibility on $U$, and recurrence of powers
in this compact semigroup gives inverses. For real $t$ the limit
\[
       \lim_{k\to\infty}(P e^{t L'/k}|_U)^k=e^{tL'_U}
\]
is positive and preserves mass. This also works for $-t$.

Let $g$ be in the connected one-site cone group. By
Lemma~\ref{lem:localgeometry} and its proof, $g$ and $g^{-1}$
are limits of rescaled isolated events. Their extensions with
an idle wire have subsequential limits $Y,Z$ by the mass bound
used there. Each intertwines $i,\pi$ with its prescribed product
action. These two maps belong to $\mathcal Q_2$, even though
they need not preserve the base. Thus $PYPZP$ belongs to the
preceding compact semigroup with identity product action. Thus $(PY|_U)(PZ|_U)$ has positive
inverse on $U$, and so does $PY|_U$. This gives separate lifts of
all group elements on either site.

For commuting Lie lifts take the closed group of triples $(g,h,S)$
of connected local cone automorphisms and a cone automorphism $S$
of $\mathcal C$ intertwining $i,\pi$ with $g\otimes h$.
Projection onto the first two factors is surjective by composition.
Its differential is surjective as well, since otherwise the
constant rank theorem and a countable chart cover would give an
image of measure zero. Restrict the Lie algebra to the inverse image
of the two semisimple parts. The solvable radical maps to zero,
so a Levi factor maps onto their sum. Splitting off its kernel
by complementary ideals gives a Lie algebra section \cite{knapp}.
For the scalar generator on each site take $I_U$. The two images
commute and the intertwining identities give the mass assertion.
Real diagonalizability for multiplications follows from the frame
calculation in Lemma~\ref{lem:spectral}, which uses only these lifts.
\end{proof}

\section{Spectral conservation and the elementary field}\label{sec:field}

An arbitrary extension of a state with prescribed marginals may
have many independent coordinates. On the compressed space we can
nonetheless recover the spectral probabilities of a local score
from its conservation. We identify a Jordan element with its trace
row and use $e$ for the identity element and $u$ for its row.

\begin{lemma}[Spectral projections of a conserved local score]\label{lem:spectral}
Let $N$ generate base automorphisms of $\mathcal C$. Write $\rho_f=(f\otimes u)\pi|_U$ for the
local row of a Jordan element $f$. If $\rho_f N=0$, then $\rho_p N=0$ for every spectral
idempotent $p$ of $f$ belonging to a distinct eigenvalue. The same holds at the second site.
\end{lemma}
\begin{proof}
For an interior dual row $b$ define
\[
          c(b)=
          \frac{\int_{\mathcal C} x\,e^{-b(x)}\,dx}
               {\int_{\mathcal C} e^{-b(x)}\,dx} .
\]
This is an auxiliary vector defined by volume in $U$. No physical assumption about a
preparation is involved. Interior dual rows dominate a positive multiple of a norm on the
cone, so differentiation under the integral is valid. The map $-\mathrm dc(b)$ from rows to
vectors is the covariance for this density and is invertible since the cone has interior in
$U$. For a cone automorphism $S$, change of variables gives
\begin{equation}\label{eq:centre}
             c(bS)=S^{-1}c(b).
\end{equation}
In particular $c=c(m)$ is fixed by all base automorphisms.

Choose a Jordan frame $p_1,\ldots,p_r$ diagonalizing $f$. The $H_j=\widehat J_{p_j}$ commute by the Lie section and the
Peirce decomposition, and sum to $I_U$.
Here and in this proof the $H_j$ denote lifted multiplications,
independent of the notation in \eqref{eq:form}. We determine which joint weights can occur in
$c$. For $i\ne j$ choose $v$ in the $ij$ Peirce space with $v^2=p_i+p_j$. Put
\[
           A=H_i-H_j,\qquad B=\widehat J_v,\qquad D=[A,B].
\]
The Peirce rules give $[A,D]=B$ and $[B,D]=-A$. Indeed the corresponding derivation on the
site sends $v$ to $p_i-p_j$ and $p_i-p_j$ to $-v$. Thus $2A,B+D,B-D$ form an $\mathfrak{sl}_2$
triple. Also $D c=0$ since the lifted derivation preserves mass. In finite-dimensional complex
representations $2A$ is diagonalizable with integral weights. The element $2D$ is conjugate to
$\mathrm i\,2A$ in the complex algebra, so its kernel occurs only in summands of even highest
weight \cite{fh}. On those summands $A$ has integral eigenvalues. Hence $c$ belongs to the sum
of the integral eigenspaces of $H_i-H_j$ for every $i,j$.

Since the differences and the sum determine the $H_j$, these operators are simultaneously
diagonalizable with real eigenvalues. This also proves the last assertion of
Lemma~\ref{lem:aux}, since every element admits a frame. Every joint weight $\alpha$ satisfies
\[
             \sum_j\alpha_j=1,\qquad \alpha_j\ge0.
\]
Indeed $\|\exp(\sum_j t_j H_j)\|\le C\exp(\max_j t_j)$ for real $t_j$. Its mass on a
normalized state is the expectation of $\sum_j e^{t_j}p_j$ on the first marginal, and a
compact base spans $U$. Letting just one $t_j$ go to $-\infty$ gives the claim. In this
simplex, integral differences of all coordinates allow only the vertices and the uniform
weight. Thus
\[
             c=\sum_j c_j+c_0 ,
\]
where $c_j$ has weight the $j$th vertex, and $c_0$ has weight $(1/r,\ldots,1/r)$. Some terms may vanish.

Write $f=\sum_j\lambda_j p_j$ and assume $f$ is nonscalar, the scalar case being immediate.
For $t$ near zero, apply \eqref{eq:centre} to $\exp(\sum_j\log(1+t\lambda_j)H_j)$, which takes
$m$ on the right to $m+t\rho_f$. We obtain
\begin{equation}\label{eq:resolvent}
          c(m+t\rho_f)=
          \sum_j\frac{c_j}{1+t\lambda_j}+
          \left(\prod_j(1+t\lambda_j)\right)^{-1/r} c_0 .
\end{equation}
For every such $t$ the left side is fixed by $\exp(sN)$, since this group fixes both rows. The
rational functions for distinct eigenvalues are linearly independent by their poles, with the
constant included for a zero eigenvalue. The last function is not rational. Its $r$th power
has a pole of order strictly between $0$ and $r$ at the negative reciprocal of any nonzero
eigenvalue. Consequently $Nc_0=0$ and $N\sum_{\lambda_j=\lambda}c_j=0$ for each distinct
$\lambda$.

For $p=\sum_{\lambda_j=\lambda}p_j$ differentiation of the frame formula gives
\[
       -\mathrm dc(m)[\rho_p]=\sum_{\lambda_j=\lambda}c_j+
                       \frac{\tr_J p}{r}\,c_0 .
\]
This vector is fixed by $\exp(sN)$. For $h=-\mathrm dc(m)$, differentiating \eqref{eq:centre}
in the row gives $h(a e^{sN})=e^{-sN}h(a)$. Thus $h(\rho_pN)=-Nh(\rho_p)=0$ and $\rho_p N=0$
by invertibility.
\end{proof}

\begin{lemma}[Rotation types]\label{lem:types}
For a noncomplex simple algebra the $K_{\rm loc}$-module $W$
is irreducible and does not occur in $\mathfrak k$.
If the dimension $\delta$ of an off-diagonal Peirce space is
greater than two, $W$ is absolutely irreducible and $\mathfrak k$
is a sum of mutually inequivalent absolutely irreducible adjoint
modules.
\end{lemma}
\begin{proof}
Irreducibility follows already from $K_*$. Use the classification
of simple Euclidean Jordan algebras and their compact derivations
\cite{fk,fh}. The real symmetric case of order $r\ge3$ has
$\dim\mathfrak k=r(r-1)/2<\dim W$. In the quaternionic case of
order $r\ge3$ the simple algebra $\mathfrak{sp}(r)$ has dimension
$r(2r+1)$, larger than $r(2r-1)-1$. The exceptional case gives
the simple algebra $\mathfrak f_4$ of dimension $52$ and $\dim W=26$.
For rank two, $W$ is the vector module of $\mathrm{SO}(m)$,
$m=\delta+1\ge2$, and $\mathfrak k=\bigwedge^2 W$.
For $m=2$ the latter is the one-dimensional trivial representation.
For $m=4$ it splits into two
inequivalent three-dimensional ideals. For $m\ge5$ it is simple
and larger than $W$. The excluded $m=3$ is the complex qubit.

For $\delta>2$ all the compact ideals just listed are simple
with simple complexification. To see absolute irreducibility of
$W$ directly, fix a Jordan frame. For $v,w$ in one pair space,
$[J_v,J_w]$ fixes the frame infinitesimally and acts on
the pair space by $z\mapsto(\langle w,z\rangle v-
\langle v,z\rangle w)/2$. These skew maps show that the common
fixed space of the pointwise frame stabilizer is diagonal.
An intertwiner therefore preserves the traceless diagonal space
and is scalar there by frame permutations. Diagonalization gives
the same scalar on $W$, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
\emph{Restrictions from the two placements.}
For each role of the common site, associate the local energy slice $f$ with the corresponding
marginal slope $D_f$, extending linearly over settings. Take the span of all these pairs and
adjoin $(e,0)$. The subscript denotes a chosen pair, with no uniqueness intended. Let
$\mathcal E$ be the space of their first entries. For independent inputs, fixing both outer
settings leaves the
row $gD_f+fD_g$ on the common site. Hence the mixed rates give
\begin{equation}\label{eq:reciprocity}
                    D_f g+D_g f=0
\end{equation}
for any two pairs, since the slopes are skew Jordan derivations. For arbitrary inputs of the first pair, \eqref{eq:rates} gives
\begin{equation}\label{eq:closure}
  (f\otimes u)\pi L=(f\otimes u)A_0\pi,\qquad
  (f\otimes u)A_0\in V\otimes\mathcal E,\qquad A_0=\pi Li .
\end{equation}
Indeed $\widehat H$ belongs to $\mathcal E\otimes\mathcal E$ by taking slices from both ends.
The left side of \eqref{eq:rates} determines the first row
for each slice. Its right side factors through $\pi$ with second
factor in $\mathcal E$. Composing with $i$ fixes that factorization
uniquely. The exchanged identities hold as well. In particular the first row in
\eqref{eq:closure} kills the hidden kernel. These properties pass to $L_U=PL|_U$ of
Lemma~\ref{lem:aux}, since $\pi P=\pi$.

Define the commuting space
\[
       \mathcal Z=\{s\in V:[J_s,J_f]=0\ \text{for all }f\in\mathcal E\}.
\]
We first claim $\mathcal E\cap\mathcal Z=\R e$. Given $z$ in the intersection, choose a pair
$(z,D_z)$. Then $D_z z=0$ by \eqref{eq:reciprocity}. For any $(f,D_f)$ the vector $D_z f$
commutes with $z$, by differentiating $[J_z,J_f]=0$ along $\exp(tD_z)$. In a frame of $z$,
commuting elements have no components between distinct eigenvalues. This follows by applying
the commutator of the two multiplications to each frame member, with the converse given by the
Peirce rules. The vector $D_f z$ has only components between distinct eigenvalues, by
differentiating its spectral idempotents. For each eigenvalue
block $p$ one has $D_f p=2p\circ D_f p$, so $D_f p$ lies in the
Peirce $1/2$-space between $p$ and its complement.
The two subspaces are
orthogonal, so \eqref{eq:reciprocity} gives $D_f z=0$ for every pair. Joint irreducibility on
$W$ forces the traceless part of $z$ to vanish, proving the claim.

\emph{What a noncomplex cone would imply.}
Assume the one-site algebra is noncomplex. Use the visible decomposition in
Lemma~\ref{lem:form}, grouping the interaction terms using a basis $(K_j)$ of the derivations,
\[
 A_0=H_0\otimes I+I\otimes K_0'
        +\sum_j(K_j\otimes J_{t_j}+J_{s_j}\otimes K_j)+S,
 \qquad S\in\mathfrak k\otimes\mathfrak k,\quad s_j,t_j\in W .
\]
Here $H_0,K_0'$ are local derivations. We prove $s_j,t_j\in\mathcal Z$.

Take the subgroup of the compact group in Lemma~\ref{lem:aux}
lying above $I\otimes k$, $k\in K_{\rm loc}$. It covers all second-site
rotations. Put $\mathcal H=\ker(\pi|_U)$, so
$U=i(V\otimes V)\oplus\mathcal H$. For each such lift $S'$,
\[
 (f\otimes u)\pi S'L_U(S')^{-1}|_{\mathcal H}
       =(f\otimes u)\pi L_U(S')^{-1}|_{\mathcal H}=0
                 \quad(f\in\mathcal E).
\]
On the span of these conjugates remove the second-site type $W$.
More precisely, complexify and subtract the sum of the compact
isotypic projectors for the constituents of $W_{\C}$ pulled back
from the rotation group. The sum is real since it is stable under
conjugation. This includes both characters of weights $1$ and $-1$
for the disk. Character averaging is linear in the conjugates, so
the displayed condition on $\mathcal H$ is retained.

On the visible block it removes exactly
$\sum_j K_j\otimes J_{t_j}$. Indeed $W$ is irreducible and is inequivalent to the trivial and
all derivation types in the noncomplex case by Lemma~\ref{lem:types}. This includes the disk,
where the derivation type is trivial. Subtract also the lifted local generator of $H_0$ on the
first site, which preserves the hidden kernel. The resulting generator $N$ has
\[
         \pi N i=I\otimes K_0'+\sum_j J_{s_j}\otimes K_j+S,
           \qquad (f\otimes u)\pi N=0
                      \quad (f\in\mathcal E).
\]
The last assertion follows because the visible first marginal derivative is zero and the
hidden row still vanishes. This construction takes place inside the auxiliary cone
automorphism algebra. It requires no physical switch for a component of $L$.

Fix $f\in\mathcal E$ and let $p$ run over its spectral idempotents for distinct eigenvalues.
By Lemma~\ref{lem:spectral}, $\exp(tN)$ preserves each probability $\rho_p$. Start at
$i(p\otimes y)$ with $y$ a normalized state. The first marginal assigns zero mass to $e-p$ at
all times. Conditioning the second output on any positive local row $b$ retains this zero.
Indeed choose $c_b$ with $0\le b\le c_b u$ and bound the conditioned mass on $e-p$ by $c_b$
times the zero marginal. The input has mass $\tr_J p$, so normalization is immaterial.
If the conditional vector is $x=w^2$, then
$0=\langle e-p,x\rangle=\langle w,J_{e-p} w\rangle$.
Since $J_{e-p}$ is positive semidefinite, $w$ and hence $x$ lie
in the Jordan subalgebra $V_1(p)$. The positive rows used here
are available by the rescaled closure in
Lemma~\ref{lem:localgeometry}. Differentiating at zero gives
\[
       (\id\otimes b)\pi N i(p\otimes y)\in V_1(p),
                   \qquad V_1(p)=\{x:p\circ x=x\}.
\]
Sum over $p$. Since derivations kill $e$, the resulting vector is
\[
          (bK_0'y)e+\sum_j(bK_jy)s_j\in\bigoplus_p V_1(p).
\]
The right-hand subspace consists of elements commuting with $f$. As $b,y$ range over spanning
sets the coefficient lists $(bK_jy)_j$ span by independence of the $K_j$. Thus every $s_j$
commutes with $f$. Vary $f$ and repeat with the sites exchanged to obtain $s_j,t_j\in\mathcal
Z$.

\emph{Contradiction from the interaction energy.}
Now $(f\otimes u)A_0$ belongs to $V\otimes\mathcal Z$ by the displayed decomposition. By
\eqref{eq:closure} it belongs to $V\otimes\mathcal E$ as well. Their intersection is
$V\otimes\R e$. The same holds on exchanging the sites. It follows that every slope formed
with a mass-zero setting annihilates all of $\mathcal E$, using skewness. If $(g,D_g)$ is such
a pair, \eqref{eq:reciprocity} implies $D_f g=0$ for every pair $(f,D_f)$. Irreducibility
again forces $g$ to be scalar. Hence all energy slices obtained with a mass-zero setting
vanish on $W$, contradicting \eqref{eq:mixedenergy}. Only the complex Hermitian matrix
algebras remain.
\end{proof}

\paragraph{A single product coupling.}
For an example at the smallest order, let $X,Z$ be Pauli
matrices on a qubit and use $\widehat H=X\otimes Z$ as both
observable and Hamiltonian in ordinary complex quantum theory.
The mixed rates cancel by antisymmetry of the commutator. The
slopes are $\Tr(Zy)\mathcal D_X$ and $\Tr(Xx)\mathcal D_Z$,
where $\mathcal D_A v=-\ii[A,v]$. Their rotations generate
$\mathrm{SO}(3)$ on the three-dimensional traceless space.
Nevertheless the scores with mass span just $\lin\{I,X,Z\}$.
Thus the hypothesis of Theorem~\ref{thm:field} is attainable
with one coupling and a proper score space. The choice of the
two factors matters. For $\widehat H=a\otimes a$ with nonscalar
$a$, one would have $\mathcal E=\lin\{e,a\}\subseteq\mathcal Z$,
contrary to $\mathcal E\cap\mathcal Z=\R e$ under the hypotheses.

\section{A fixed energy with variable curvature}\label{sec:dark}

For a complex wire, traceless scores and derivations transform in
the same way under rotations. The separation in the preceding
proof stops precisely there. It is natural to ask whether the full
mixed test has already fixed the observed motion.

\begin{proposition}[A one-parameter family]\label{prop:signs}
In order five there is a family satisfying all assumptions of
Theorem~\ref{thm:field}, with continuous reversible dynamics on
every finite extension. For all real $\kappa$ the potential
$\widehat H$ and $R'(0)$ are the same, but
\begin{equation}\label{eq:curvature}
                      \ell''(0)=-200\kappa^2 .
\end{equation}
Even at $\kappa=0$ the product derivative need not be a scalar
multiple of the commutator with the measured energy.
\end{proposition}
\begin{proof}
Use complex particles of order five, with basis indexed by $0,\ldots,4$. Write
$P_j=|j\rangle\langle j|$ and $X_{ij}=|i\rangle\langle j|+|j\rangle\langle i|$. Put
\[
        A=X_{04},\qquad F=X_{01},\qquad G=X_{02},\qquad
        \widehat H=A\otimes A+F\otimes I+I\otimes G.
\]
The measured energy is $H(z)=\Tr(\widehat H\pi z)$. Its endpoint slices span just
$\lin\{I,F,G,A\}$ with the mass included. On $W\otimes W$ the energy has exactly one product
term, $A\otimes A$.

Use the classical sign construction of \cite{curvature,replace}, a version of latent
composition \cite{latent}. There is one sign $s=\pm1$ per unordered pair. At each width take
lists of positive quantum blocks indexed by all signs, normalized by total trace. Independent
preparation inserts independent fair signs across the cut. Discard sums over incident signs
and traces out the removed particles. Permutations carry the signs with their endpoints. On an
ordered pair use the same rule everywhere, preserving signs and conjugating in each block by
$\exp(-\mathrm it Q_s)$, where
\begin{equation}\label{eq:signs}
        Q_s=\widehat H+\big(X_{23}+(1+\kappa s)P_3\big)\otimes I-I\otimes X_{13}.
\end{equation}
The extra terms describe motion within the measured energy levels. A fixed assembly with
several edges uses the sum of its placed matrices $Q_s$, one orientation per edge, and the sum
of its measured energies. All these evolutions are reversible and continuous with spectators.
Allow arbitrary block preparations and destructive tests on internal signs and quantum data.
Close these prescriptions under the finite circuit operations of Section~\ref{sec:tests}. A
sign crossing two disjoint operations survives with its endpoints, is summed out on deletion
of either one, and is freshly initialized if either endpoint is new. The two operations
therefore commute, and inserting each fresh sign once gives associativity. A history acts on
internal blocks by a linear map. Its action on all crossing signs is fixed by the partial
injection of surviving input wires into the output. Summing the maps separately for each such
injection gives finite-dimensional event spaces at fixed input and output widths, including
extensions by arbitrary spectators. To see composition explicitly,
let $p$ be the partial injection for a history with $n$ output
wires and let $k$ spectators be idle. For old and new crossing
sign arrays $c,c'$ the stochastic kernel is
\[
  2^{-(n-|\operatorname{dom}p|)k}
   \prod_{i\in\operatorname{dom}p}\prod_{j=1}^k
           \mathbf1\{c'_{p(i)j}=c_{ij}\}.
\]
Composition keeps exactly the signs carried by the composed
injection. This concerns crossing signs only. Signs internal to
a newly prepared block can be correlated with its quantum data.
Joint tests separate all blocks.

The extra generator at the first endpoint commutes with $A,F$, and the one at the second
commutes with $A,G$. Thus $[Q_s,\widehat H]=0$. For distinct incident edges the two
commutators between their measured potentials cancel by antisymmetry. Extra terms at the
shared site commute with $A$ in either role. When the roles differ their remaining
contributions cancel because
\[
        [X_{23},G]=[X_{13},F]
           =|3\rangle\langle0|-|0\rangle\langle3|,
          \qquad [P_3,F]=[P_3,G]=0 .
\]
For equal roles the separate commutators vanish. This proves the full mixed identity in every
sign block, even on correlated triples, and conservation of the total measured energy for
every stated assembly.

Averaging over the independent sign, the endpoint slopes have Hamiltonians
\[
             U+\Tr(Ay)A,\qquad V+\Tr(Ax)A,\qquad
             U=F+X_{23}+P_3,\qquad V=G-X_{13}
\]
for normalized settings $y,x$. They vary with the setting and generate all traceless
Hamiltonians modulo scalars. Indeed their Lie algebra contains the directions of $A,U,V$.
Double commutation with $A$ isolates $F,G$, since $[A,[A,U]]=F$ and $[A,[A,V]]=G$. Then
$G-V=X_{13}$ and $[X_{13},[F,G]]=X_{23}$, leaving $P_3$ as well. The signs from using the
Hermitian Lie bracket $-\mathrm i[\cdot,\cdot]$ do not affect the span. The symmetric edges
obtained this way form a connected graph. Commuting a marked diagonal with an incident
symmetric edge gives the other Hermitian direction on that edge, and their bracket gives the
diagonal difference. This propagates the diagonal directions from $P_3$ across the graph.
Brackets along paths give both directions on every missing edge. Simplicity of
$\mathfrak{su}(5)$ now gives real irreducibility on the traceless Hermitians.

The variance of a random Hamiltonian enters averaged short-time
dynamics quite generally \cite{kropf}. The point here is that
the same freedom survives all the overlap comparisons. Set $\overline Q=(Q_++Q_-)/2$ and $J=\mathcal D_{P_3}\otimes\id$, with the identity on
the real one-site matrix space. The product response averages the two evolutions with
generators $\mathcal D_{\overline Q}\pm\kappa J$. In detail, writing $D=\mathcal D_{\overline
Q}$, we have
\[
       R(t)=\tfrac12(e^{t(D+\kappa J)}+e^{t(D-\kappa J)}),
       \qquad R'(0)=D .
\]
The terms linear in $\kappa$ cancel in the second derivative
even for noncommuting summands. Hence
\[
        R''(0)-R'(0)^2=\kappa^2J^2,\qquad
        \ell''(0)=25\kappa^2\,\Tr(\mathcal D_{P_3}^2)=-200\kappa^2 .
\]
The squared one-site generator is minus the identity on the eight real off-diagonal directions
incident to level $3$ and zero elsewhere.
In fact, for the pair blocks ordered by sign,
\[
 \pi L(z_+,z_-)=D(z_++z_-)+\kappa J(z_+-z_-).
\]
On $(h,-h)\in\ker\pi$ this is $2\kappa Jh$, nonzero for
$\kappa\ne0$ and $h=X_{03}\otimes P_0$. None of the tested
marginal rows sees this term, because $P_3$ commutes with $A,F,G$.
At $\kappa=1$ the curvature is $-200$. To see the failure of the scale relation for every $\kappa$,
the measured matrix commutes with $P_3\otimes I$, while $\overline Q$ does not, owing to
$X_{23}\otimes I$.
\end{proof}

\section{From energy slices to a common marginal law}\label{sec:graph}

We first impose only the assumptions of Theorem~\ref{thm:scale}(i). The
argument has three steps. We determine both marginal currents on
the entire pair, recover the product derivative on independently
prepared inputs, and then extend the product equation to every input.
The third step is where continuity with a spectator enters.

For each member and each choice of shared site, form the pair
$(f,D)$ of its energy slice and slope. All slopes are skew
derivations in the Jordan coordinates of Lemma~\ref{lem:localgeometry}.
Indeed the two-sided marginal limit works separately for each
isolated reversible interaction, and in these coordinates every
connected trace-preserving cone automorphism is a Jordan automorphism.
On the real span of these pairs and $(e,0)$,
\begin{equation}\label{eq:family}
             Dg+D'f=0 \qquad ((f,D),(g,D')\ \text{in the span}).
\end{equation}
This is \eqref{eq:mixed} evaluated on three independent inputs.
Since the scores span, any pair with scalar first entry has
$D=0$. If the selected potential had zero mixed part, every
slope difference at that bond would be paired with a scalar score.
This contradicts setting dependence. Theorem~\ref{thm:field}
therefore applies to the selected bond.

Use $V=\Herm_d(\C)$, $u=\Tr$, $e=I$ on all copies. A row is
identified with its Hermitian matrix by trace pairing. A derivation
has the unique form $\mathcal D_U=-\ii[U,\cdot]$ for traceless
Hermitian $U$ (also immediate from the brackets of the $J_s$).
Write $F$ for the traceless part of a slice. The span of the projected pairs $(F,U)$ is the graph of a real
linear map $\Phi:W\to W$. Indeed, the first projection is surjective
by calibration and has zero kernel by \eqref{eq:family}. By \eqref{eq:family},
\[
             [\Phi F,G]=[F,\Phi G],\qquad [F,\Phi F]=0 .
\]
The scalar conclusion is the traceless case of
\cite[Theorem~2]{snk}, extending by zero on $I$ and multiplying by
$-\ii$. For a direct proof, take a traceless diagonal $D$ with simple
spectrum. Then $\Phi D$ is diagonal and for $i\ne j$,
\[
     (\Phi X)_{ij}=
       \frac{(\Phi D)_{ii}-(\Phi D)_{jj}}{D_{ii}-D_{jj}}X_{ij}.
\]
Fixing $X_{ij}\ne0$ makes the ratio independent of $D$. Adding two
successive diagonal gaps and varying them independently shows that
all ratios on a triple coincide. For $d=2$ there is only one ratio.
By continuity and tracelessness $\Phi$ is scalar on this diagonal
subspace. Repeating in every basis makes every nonzero vector an
eigenvector, so $\Phi=\lambda I$ on $W$. The varying slope gives
$\lambda\ne0$.

There is a second way to recognize this scalar restriction.
The trilinear form $(f,g,h)\mapsto\langle D_f g,h\rangle$
on $W$ is alternating by \eqref{eq:family} and skew-adjointness.
Each first-slot contraction lies in the represented derivation
algebra. In complex order $d\ge3$ this is the proper irreducible
adjoint subalgebra $\mathfrak{su}(d)\subset\mathfrak{so}(W)$
(the dimensions are $d^2-1$ and $(d^2-1)(d^2-2)/2$).
Nagy's theorem on skew-symmetric prolongations
\cite[Theorem~1.1]{nagy} leaves only the Cartan three-form up
to scale. This argument requires a single-valued map on all
of $W$. In Theorem~\ref{thm:field} we have only a partial
relation, and the full orthogonal algebra for spin factors
would fall outside that proper-subalgebra theorem.

Let $\mathcal M$ denote the space of rows
$p\otimes I+I\otimes q$, and put $H_\alpha^c=\lambda\widehat H_\alpha$.
Since
\begin{equation}\label{eq:two}
 \mathcal D_{a\otimes b}
    =\mathcal D_a\otimes J_b+J_a\otimes\mathcal D_b,
       \qquad J_a x=(ax+xa)/2 ,
\end{equation}
the two marginals of the proposed commutator agree on independent
inputs with the slopes just obtained. Equation~\eqref{eq:rates}
puts each tested marginal row after $L_\alpha$ in the row space of
$\pi$. Spanning, mass conservation and $\pi i=I$ now give
\begin{equation}\label{eq:locals}
       l\,\pi L_\alpha=l\,\mathcal D_{H_\alpha^c}\pi
                    \qquad(l\in\mathcal M)
\end{equation}
as rows on \emph{all} of $V_2$. A term acting only on correlations
would be missed by reading this as the full equation.

\section{Recovering joint probabilities from the two marginal equations}\label{sec:lift}

We give a local two-level argument that applies on two different
spaces. On the auxiliary cone it determines the first derivative
on independently prepared inputs. On the original pair it also
controls the kernel of $\pi$.

\begin{lemma}[From marginal to product rows]\label{lem:upgrade}
Let $\pi$ be a linear readout from a finite-dimensional ordered space
into $\Herm_d(\C)\otimes_\R\Herm_d(\C)$, $d\ge2$. Suppose its proper
cone has compact spanning base $\{v\ge0:m(v)=1\}$ for $m=\Tr\pi$. Suppose its positive vectors test
nonnegatively against all products of positive matrices.
Assume commuting Lie algebra lifts of the two local congruence
actions to cone automorphisms, intertwining $\pi$ on the full
space. Both lifts are Lie homomorphisms. The lifts of $J_s$ are
diagonalizable over $\R$ and that of
$J_I$ is the identity. Suppose a normalized automorphism generator
$N$ and a Hermitian $H$ satisfy
\[
             l\,\pi N=l\,\mathcal D_H\pi\qquad(l\in\mathcal M).
\]
Then $\pi N=\mathcal D_H\pi$.
\end{lemma}

\begin{proof}
\emph{Fixed marginals and local filters.}
Let $Y_s,K_s$ denote the lifts on one site of $J_s,\mathcal D_s$.
Write the site explicitly when necessary. Suppose
$m e^{tY_s}N=0$ for every real $t$. Then
$N_t=e^{tY_s}Ne^{-tY_s}$ is in the Lie algebra of the normalized
automorphism group. In a metric invariant under this compact group
the $N_t$ are skew-adjoint and
\[
             \|N_t\|_F^2=-\Tr N_t^2=-\Tr N^2 .
\]
Thus the conjugates are bounded in both time directions. In a
real eigenbasis of $Y_s$ this forces $[Y_s,N]=0$.

If $l\pi N=0$ for all $l\in\mathcal M$, the preceding argument
works for every $s$ on the first site, since
$m e^{tY_s}=(e^{ts}\otimes I)\pi$. Consequently
\[
    (s\otimes q)\pi N=(I\otimes q)\pi Y_sN
                       =(I\otimes q)\pi N Y_s=0 .
\]
This proves uniqueness of $\pi N$ for prescribed marginal rows
by subtraction of generators.

\emph{Reduction to simple couplings.}
Scalar and one-site terms are handled by zero and lifted rotations.
Subtract them from the equation. If the remaining $H\in W\otimes W$
is zero, uniqueness finishes the proof. Otherwise the local unitary
orbit of $H$ spans $W\otimes W$. The complexification of $W$ is the
simple adjoint module of $\mathfrak{sl}_d(\C)$, and the external
tensor product is irreducible for the product group \cite{fh}.
Local unitary conjugations lift by exponentiating the $K_s$.
Conjugate $N$ and take real linear combinations in the normalized
Lie algebra. For every $a,b\in W$ we thus obtain some $N_{ab}$
with marginal equations for $a\otimes b$. The readout $\pi N_{ab}$
is bilinear and covariant under local rotations by uniqueness.
No choice of covariant generators on the kernel is required.

For Hermitian $p,q$ define the row
\[
 R(a,b;p,q)=(p\otimes q)\Delta_{ab},\qquad
       \Delta_{ab}=\pi N_{ab}-\mathcal D_{a\otimes b}\pi .
\]
Here $R$ with four arguments denotes a discrepancy, distinct from
the observed path $R(t)$. If $[s,a]=0$ on the first site then
$m e^{tY_s}N_{ab}=0$ by the marginal equation. Thus $N_{ab}$
commutes with $Y_s$. Left and right multiplication show that
$\mathcal D_{a\otimes b}$ commutes with $J_s\otimes\id$, so
\begin{equation}\label{eq:move}
   R(a,b;p,q)Y_s=R(a,b;J_s p,q)\qquad([s,a]=0).
\end{equation}
Setting $p=I$ proves $R(a,b;s,q)=0$ whenever $[s,a]=0$.
The same holds on the other site. In particular identity components
of the row arguments can be dropped. Polarization makes $R$
alternating separately in $(a,p)$ and $(b,q)$ on $W$.

\emph{Two-level reduction.}
Diagonalize $a$ and decompose $p$ into diagonal and off-diagonal
pairs. For a given pair $i,j$, subtract from $a$ a diagonal matrix
constant on that pair, leaving $(a_i-a_j)(P_i-P_j)/2$.
Only the latter term contributes. A change of basis within the
plane makes the two remaining directions multiples of the Pauli
matrices $X,Y$. Do this on both sites. Using the same notation for matrices in the two planes, it
suffices to eliminate
\[
             r_0=R(X,X;Y,Y)
\]
for arbitrary choices of two planes, with each Pauli triple
$X,Y,Z$ extended by zero on its orthogonal complement.
We use $[X,Y]=2\ii Z$ and cyclic permutations.

Consider the first site. Equation~\eqref{eq:move}, $J_XY=0$ and
alternation give $r_0 Y_X=r_0 Y_Y=0$. For a local rotation
$g=e^{-\ii tX}$ with lift $e^{tK_X}$, covariance reads
\[
 R(a,b;p,q)e^{tK_X}=R(g^*ag,b;g^*pg,q).
\]
Hence $r_0K_X=-2R(X,X;Z,Y)$, $r_0K_X^2=-4r_0$ and
$r_0K_XY_Z=0$, the last by alternation and \eqref{eq:move}.
The lifted brackets are $[K_X,Y_Y]=2Y_Z$ and
$[Y_Y,Y_Z]=-K_X/2$. It follows that
\[
 r_0K_XY_Y=2r_0Y_Z,\qquad
 2r_0=-\tfrac12r_0K_X^2=r_0K_X[Y_Y,Y_Z]=2r_0Y_Z^2.
\]
Thus $r_0 Y_Z^2=r_0$ on either site.

\emph{Testing the remaining row.}
For $\epsilon=\pm1$ use the positive limits
\[
       B_\epsilon=\lim_{t\to\infty}e^{-t}\exp(\epsilon tY_Z).
\]
Indeed $m\exp(\epsilon tY_Z)v\le e^t m(v)$ for $v$ positive
and $t\ge0$, by the marginal. The rescaled operators are bounded
on a spanning base and real diagonalizability gives the limits.
They project onto the respective eigenspaces for $\epsilon=\pm1$ of $Y_Z$ (possibly zero).
By $r_0Y_Z^2=r_0$ the row $r_0$ vanishes on
every other eigenspace. Thus $r_0(B_++B_-)=r_0$ on each site.
It suffices, by commutation of the lifts, to test $r_0$ on
$v=B_\epsilon^{(1)}B_\eta^{(2)}z$ for positive $z$.
The projected vector is
$\pi v=\mu P_\epsilon\otimes P_\eta$ with $\mu=m(v)$, where
$P_\epsilon$ is the rank-one projector for eigenvalue $\epsilon$
of the respective $Z$. This follows by taking the same limits
of the visible congruences.

Use the two combinations
\[
           H'=X\otimes X+\epsilon\eta\,Y\otimes Y,\qquad
           N'=N_{XX}+\epsilon\eta\,N_{YY}.
\]
On the product of the two planes the flip amplitude from
$|s,t\rangle$ to $|-s,-t\rangle$ is $1-\epsilon\eta st$,
using $Y|s\rangle=\ii s|-s\rangle$ for $s=\pm1$.
The operator vanishes on the orthogonal complement.
The only coupled lines of $H'$ are
$|\epsilon,-\eta\rangle$ and $|-\epsilon,\eta\rangle$.
It annihilates $|\epsilon,\eta\rangle$ and commutes with
$P_\epsilon\otimes I+I\otimes P_\eta$.
The marginal equations conserve the expectation $2\mu$ of this
sum along $e^{tN'}v$. Both marginal probabilities therefore stay
at their maximum $\mu$. The two marginals are fixed rank-one
multiples, which fixes their entire product table. Indeed,
conditioning on any $0\le q\le I$ gives a first matrix between
zero and $\mu P_\epsilon$. It is a multiple of $P_\epsilon$,
and its trace is given by the second marginal. This uses only
positivity on product rows.

Thus $\pi N'v=0=\mathcal D_{H'}\pi v$. Test with $Y\otimes Y$.
The contribution $R(Y,Y;Y,Y)$ vanishes by alternation, leaving
$r_0v=0$. Summing over the four filters proves $r_0=0$ on the
whole cone and hence on its span. This proves the lemma.
\end{proof}

\begin{corollary}[A flow on the compressed pair]\label{cor:prod}
Under the assumptions of Theorem~\ref{thm:scale}(i), put
$L_{\alpha,U}=PL_\alpha|_U$. Then
\[
  \pi L_{\alpha,U}=\mathcal D_{H_\alpha^c}\pi|_U,\qquad
  \pi L_\alpha i=\mathcal D_{H_\alpha^c}.
\]
Moreover for $t\ge0$ the map $E_{\alpha,t}=e^{t L_{\alpha,U}}P$
belongs to $\mathcal Q_2$ and obeys
\begin{equation}\label{eq:compressed}
 \pi E_{\alpha,t} z= e^{-\ii t H_\alpha^c}
                  (\pi z)e^{\ii t H_\alpha^c}\qquad(z\in V_2).
\end{equation}
\end{corollary}
\begin{proof}
Restrict \eqref{eq:locals} to $U$ and use $\pi P=\pi$. All
positive vectors in $U$ are positive pair vectors. Lemmas~\ref{lem:aux}
and~\ref{lem:upgrade} give the first identity, and composition
with $i$ gives the second. Integration on $U$ gives
\eqref{eq:compressed}. Finally
\[
             E_{\alpha,t}
             =\lim_{k\to\infty}(P e^{tL_\alpha/k}P)^k
\]
belongs to the closed semigroup $\mathcal Q_2$ by Lemma~\ref{lem:aux}.
The equality follows by the Euler formula on $U$ with an initial
projection. In particular $E_{\alpha,0}=P$.
\end{proof}

\begin{proof}[Proof of the state-image claim in Theorem~\ref{thm:scale}(i)]
Write $S_j=\pi_j\Omega_{A^j}$. We show that the unitary in
\eqref{eq:compressed}, placed on any two sites, preserves this
compact image, without assuming that $P$ itself can be performed.

Choose rescaled actual pair events $B_k\to E_{\alpha,t}$ on the
isolated pair. On any normalized $j$-wire input $z$, apply the
same rescaled events with the other wires idle. The positive outputs
have masses tending to one, by first discarding all spectators.
For a product row $b$ on the spectators, write $z_b$ for the
conditional pair vector. Testing $b$ first gives projected pair
output $\pi B_k z_b\to\pi E_{\alpha,t}z_b$. Since these spectator
rows span the spectator product coordinates, the entire product
table converges to the prescribed unitary conjugation of $\pi_j z$.
Normalizing the outputs leaves this limit unchanged. Closedness
of $S_j$ puts the result in $S_j$. This reasoning does not take a
limit of generators on $j$ wires.

The same argument for local rotations uses the one-site
approximants of Lemma~\ref{lem:localgeometry}. Inverse conjugations
preserve $S_j$ by recurrence in the compact unitary group.
Consequently the closed group of unitary conjugations preserving
$S_j$ contains these local rotations and pair flows.

The Lie algebra generated on two sites contains the nonzero
interaction part of the selected Hamiltonian after subtraction
of local terms and omission of scalars. Its orbit under local
rotations spans $W\otimes W$ as in Lemma~\ref{lem:upgrade}.
Together with the local directions this gives all traceless
two-site Hamiltonians. Induct on $j$, using the same adjoint
module argument on a block of $j-1$ sites and the last site
with one interaction across the cut. Thus the projected set is
invariant under all unitary conjugations.

Each projected state has trace one and tests nonnegatively
against all products of rank-one projectors. Rotating the state
now gives nonnegativity against every rank-one projector, hence
matrix positivity. Conversely, the orbit of a prepared pure
product contains every pure projector, and convexity gives every
density matrix.
\end{proof}

\section{When the actual pair motion descends to product data}\label{sec:all}

Compression can erase coordinates in $\ker\pi$. To remove it
we construct invertible local filters on the original pair.
This is the only use of continuity with an idle wire. We give the
probe construction of \cite{curvature} with a normalized limit
argument for the transport of local generators.

\begin{lemma}[Local filters with an idle wire]\label{lem:idle}
Suppose the selected bond satisfies the isolated assumptions on
a complex wire, $\pi Li=\mathcal D_{H^c}$ with a nonzero two-body
part in $H^c$, and its extension by one idle wire is a continuous
semigroup from the identity. Then the commuting lifts required
in Lemma~\ref{lem:upgrade} exist on $V_2$ itself.
\end{lemma}

\begin{proof}
\emph{Simultaneous actions.}
Take the closure $\mathcal Q_1$ of nonnegative multiples of
the two actions of an actual local event, on one wire and on
that wire with one spectator. Use the same multiplier in both
components. For an actual event $F$ and its extension $F^{[1]}$
on the first wire,
\[
 F^{[1]}i=i(F\otimes I),\qquad
 \pi F^{[1]}=(F\otimes I)\pi,\qquad
 (u\otimes u)\pi F^{[1]}=(uF\otimes u)\pi .
\]
The identities follow by testing the other output first and
pass to simultaneous limits. The tuples form a semigroup under
composition. Write $\mathrm{pr}$
for the isolated component. The spectator can be discarded first,
so mass preservation of the isolated component implies it for
the pair. Define
\[
 \mathfrak w=\{Y:e^{tY}\in\mathcal Q_1\ (t\ge0)\},\qquad
 \mathfrak a=\mathfrak w\cap(-\mathfrak w).
\]
The Lie product formula makes $\mathfrak w$ a closed convex cone.
The group of invertible tuples in $\mathcal Q_1$ with inverse there
is relatively closed in the product of general linear groups. Its
Lie algebra is $\mathfrak a$, and its conjugations preserve
$\mathfrak w$. Scalar dilations give the identity generator in
$\mathfrak a$. We shall use
\begin{equation}\label{eq:nil}
 Y\in\mathfrak w,\quad\mathrm{pr}\,Y=0,\quad
       Y\text{ nilpotent}\quad\Longrightarrow\quad Y=0 .
\end{equation}
Indeed the exponential then preserves both compact bases for
$t\ge0$ and is a bounded polynomial.

\emph{A nearly orthogonal outcome.}
Supply a probe $xx^*$ at the second port and condition its output
on $(y+\epsilon x)(y+\epsilon x)^*$ for orthogonal unit vectors
$x,y$ and real $\epsilon$. These positive rows are available in
rescaled closure by Lemma~\ref{lem:localgeometry}. They give a tuple
$B(t,\epsilon)\in\mathcal Q_1$ for contact time $t$. The spectator
may be present, since a contraction is continuous in the row by
testing the remaining wires first. Both components start at
$\epsilon^2 I$ and have right derivatives $G(\epsilon)$ in time
at zero by the two finite-dimensional semigroup assumptions.

At $\epsilon=0$ the isolated derivative is zero by positivity
for both signs of time at a zero probability. On a positive input
with a spectator, discard it first to see that the output mass
is $O(t^2)$ as well. Hence $G(0)=0$ in both components.
Writing $G(\epsilon)=\epsilon Z+O(\epsilon^2)$, Euler products
of $B(t,\epsilon)/\epsilon^2$ give $G(\epsilon)/\epsilon^2\in
\mathfrak w$ for $\epsilon\ne0$. Multiply by $|\epsilon|$ and
take the two one-sided limits to obtain $Z\in\mathfrak a$.

Put $\rho(D)v=Dv+vD^*$. By the known product derivative,
\[
 \mathrm{pr}\, Z=\rho(-\ii H^c_{yx}),\qquad
 H^c_{yx}=(I\otimes y^*)H^c(I\otimes x).
\]
Varying the phase of $y$ supplies its other complex direction.
The matrices $xy^*$ with $x\perp y$ span the traceless complex
matrices over $\C$. They include off-diagonal units and yield
diagonal differences by taking the sum and difference of two
basis vectors. Thus one can contract the second factor against
any traceless Hermitian and also against its imaginary multiple.
Remove scalar terms using the identity generator. The nonzero
two-body part implies
\[
   E=\{h\in W:\rho(h),\rho(\ii h)\in\mathrm{pr}\,\mathfrak a\}
                     \ne0 .
\]

\emph{Transport by marginal motions.}
Every marginal slope of the selected bond, in either port, has a lift $Y\in\mathfrak w$ by a fresh
setting, discard and the forward Euler limit with or without a
spectator. Its projection is $\rho(R)$ for traceless skew-Hermitian
$R$. Fix $0\ne h\in E$ and take $J,K\in\mathfrak a$ above
$\rho(h),\rho(\ii h)$ respectively. Average $J$ under the compact
closure of $e^{tK}$, which preserves both bases in both time
directions. The projection stays unchanged and we have $[J,K]=0$.

Decompose the traceless complex matrix $R=\sum_\nu R_\nu$ by
$[h,R_\nu]=\nu R_\nu$, with real frequencies. We show that for
every nonzero frequency both $\rho(R_\nu)$ and $\rho(\ii R_\nu)$
belong to $\mathrm{pr}\,\mathfrak a$. At each elimination step we require only $Y\in\mathfrak w$
and $\mathrm{pr}\,Y=\rho(R)$, where $R$ is traceless and may
no longer be skew-Hermitian. The representation $\rho$ is
faithful on this real Lie algebra, since its kernel on all matrices
consists of imaginary scalars.

If the largest positive frequency present is $\nu$, take a
subsequential limit
\[
  Z=\lim_{t\to\infty}
       \frac{\exp(t\operatorname{ad}J)Y}
            {\|\exp(t\operatorname{ad}J)Y\|}.
\]
The projection of the numerator is $\sum_\gamma e^{t\gamma}
\rho(R_\gamma)$, so the denominator grows at least as $c e^{t\nu}$
for some $c>0$. On the sum of generalized eigenspaces with
nonpositive real part, the numerator component grows at most
polynomially and hence disappears after division.
The unit vector $Z\in\mathfrak w$ lies in the
sum of generalized eigenspaces of $\operatorname{ad}J$ with
positive real part. Every tuple there is nilpotent, since conjugation
by $e^{-tJ}$ takes it to zero while preserving the characteristic
polynomials. By \eqref{eq:nil}, $\mathrm{pr}\,Z$ is nonzero, hence
a positive multiple of $\rho(R_\nu)$.
Indeed the projected direction transforms as
$\rho(e^{\ii t h}R_\nu e^{-\ii t h})=\rho(e^{\ii t\nu}R_\nu)$
under conjugation by $e^{tK}$.
Conjugation by $e^{\pi K/\nu}$ reverses this projection and keeps
$Z$ in the positive real-part subspace since $J,K$ commute.
Adding the conjugate to $Z$ gives zero by \eqref{eq:nil}.
Thus $Z\in\mathfrak a$. Using $e^{\pi K/(2\nu)}$ instead gives
the imaginary direction. Subtract a multiple of $Z$ from $Y$
to remove this projected frequency, retaining membership in
$\mathfrak w$. Iterate on the remaining positive frequencies and
then use $-h,-J,-K$ for the negative ones.

For the original skew-Hermitian $R$, the matrix
$[R,h]=-\sum_\nu\nu R_\nu$ is Hermitian and belongs to $E$.
This is exactly the marginal action on $h$. Joint irreducibility
now gives $E=W$.

\emph{The two lifts.}
The projection of $\mathfrak a$ contains the real simple algebra
$\rho(\mathfrak{sl}_d(\C)_{\R})$. On its inverse image use a Levi
section as in Lemma~\ref{lem:aux}, and add the scalar generator.
This gives a Lie lift of all local congruence generators. The
tuples intertwine product preparation and readout by disjoint
conditioning and passage to limits. Placed on opposite sites the
two Lie lifts commute by interchange, first for approximating
events and then for their limits. The frame calculation of
Lemma~\ref{lem:spectral} gives real diagonalizability of the
lifted $J_s$ here too.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:scale}]
Corollary~\ref{cor:prod} supplies the product derivative needed
by Lemma~\ref{lem:idle} for the selected interaction. Its lifts
are local, so we can use them for every member of the family.
Apply Lemma~\ref{lem:upgrade} on the original pair to
\eqref{eq:locals}. This gives \eqref{eq:hamiltonian} on all inputs.
By integration,
\[
 \pi e^{tL_\alpha}z
     =e^{-\ii t\lambda\widehat H_\alpha}
        (\pi z)e^{\ii t\lambda\widehat H_\alpha}.
\]
In particular $\ker\pi$ is invariant and the
observed determinant on independent inputs is one at every time.
The use of both endpoint roles gives the same convention for the
complex structure on both wires.

For any actual placement on $j$ wires, test arbitrary product
rows on the other $j-2$ sites first. Applying the integrated
identity to the resulting unnormalized pair vector proves the
same conjugation on $\pi_j$ with identities on the other sites.
No evolution law on the remaining hidden coordinates is needed.
\end{proof}

\begin{example}[Full calibration with an invisible sign]\label{ex:swap}
Keep the sign model of Proposition~\ref{prop:signs} at any order
$d\ge2$. On every edge take both the measured matrix and the
generating matrix in every sign block to be the exchange operator
$S(x\otimes y)=y\otimes x$ on Hilbert vectors. The Hamiltonian
acts on the quantum factors with all signs fixed. A structural
permutation would also transport the incident signs. The mixed rates
cancel by antisymmetry. Since $\Tr(S(a\otimes b))=\Tr(ab)$,
the two slices at $b$ are $b$ and the slopes are $\mathcal D_b$.
They span the traceless Hamiltonians modulo scalars, so simplicity
gives irreducibility and the setting dependence is explicit.
Here $\lambda=1$. Two states with identical quantum matrices
and opposite definite signs can be distinguished by a joint test
and have identical product data. This verifies directly the
distinction between the image statement and local tomography.
\end{example}

\subsection{Why the extra continuity assumption matters}

\begin{proposition}[The row test does not ensure descent]\label{ex:jump}
There is a calibrated qubit bond satisfying the hypotheses of
Theorem~\ref{thm:scale}(i), including the full mixed test in
every role, with an exactly conserved isolated energy. Its product
response on independent inputs agrees with the exchange motion at
every time. Yet $\pi L$ does not annihilate $\ker\pi$. With one
idle wire the actual channels obey the semigroup law and are
discontinuous at zero.
\end{proposition}

\begin{proof}
\emph{State spaces and readout.}
Use a variation of the matching constructions in \cite[Sec.~9]{curvature}.
Here each marked pair carries a single qubit in place of its two
ordinary qubits. At width $n$ take a direct sum over matchings $J$
of disjoint unordered pairs of sites. The summand for $J$ is a
quantum matrix space on $n-|J|$ qubits, one for each singleton
and one for each edge of $J$. Take lists of positive matrices of
total trace one. Arbitrary correlations inside a block are allowed.
Independent preparation tensors blocks and takes the union of the
matchings. Permutations relabel sites and their qubit factors.

To separate the two ends of a mark, use the trace-preserving
channel
\[
 \Lambda(\tau)=\langle0|\tau|0\rangle P_+
                    +\langle1|\tau|1\rangle P_-,
 \qquad P_\pm=|\Phi_\pm\rangle\langle\Phi_\pm|,\quad
 |\Phi_\pm\rangle=(|00\rangle\pm |11\rangle)/\sqrt2 .
\]
It measures in the $Z$ basis and prepares the indicated Bell
state, so it acts positively also with an arbitrary reference.
It is symmetric in its two outputs. Either marginal is
$\Tr(\tau)I/2$ and $S\Lambda(\tau)=\Lambda(\tau)S=\Lambda(\tau)$
for the exchange operator $S$.

\emph{Operations.}
Allow all block preparations and destructive block tests. When a
test acts on a subset, first decode each mark crossing the cut
by $\Lambda$, deleting the mark. Then test the resulting internal
blocks. Discard is the trace test. Thus product readout decodes
all marks and sums the resulting ordinary matrices. In particular
\[
       i(B)=(B,0),\qquad \pi(B,\tau)=B+\Lambda(\tau)
\]
on a pair. The ordinary sector alone supplies every quantum state
on any number of wires.

For $t>0$ a contact on two addressed sites decodes only the
marks crossing from those sites to the rest. If the sites carry
a common mark, rotate its qubit by $e^{-\ii tX}$, retaining the
mark. Otherwise apply $e^{-\ii tS}$ to the two ordinary qubits.
Take the actual identity at $t=0$. An untouched wire alone has
no decoding instruction.

These rules define a finite causal theory on closing under finite
circuits. All block operations used above are completely positive.
Two disjoint active operations decode a mark between them once,
in either order, before acting on its separate outputs. Other
decodings concern disjoint factors, and neither operation creates
marks to an external site. This proves interchange, including
discard and tests. Reordering or adjoining independent systems
respects the same rules. Joint tests separate the lists.

For clarity about event spaces with arbitrary references, fix
input and output widths. For a history, each input site marked
to a spectator is either routed untouched to an output or its
mark is decoded at the first active operation involving that
site. The latter decodings may all be moved to the input since
earlier operations leave these sites untouched, up to relabeling.
For each subset of such input sites and each partial injection
of the survivors into the output, record the linear block maps
on the remaining internal factors, including the local outputs
of the decodings. The untouched marked qubits and all spectator
factors carry identity maps. This finite list, summed over histories
with the same routing, determines the action with any spectator.
It is independent of which spectator labels occur as partners.

\emph{The tests.}
On an isolated pair the action is
\[
 (B,\tau)\longmapsto
  \big(e^{-\ii tS}B e^{\ii tS},\,e^{-\ii tX}\tau e^{\ii tX}\big).
\]
It is continuous and reversible and preserves the energy
$H(B,\tau)=\Tr(SB)+\Tr\tau=\Tr(S\pi(B,\tau))$.
The slices and slopes are $b$ and $\mathcal D_b$ in either role,
as in Example~\ref{ex:swap}. On the marked sector both marginals
are constant, and $\mathcal D_S\Lambda(\tau)=0$. Thus both
marginal equations \eqref{eq:locals} hold with $\lambda=1$ on the
entire pair. In \eqref{eq:rates} the left side therefore agrees
with ordinary exchange on $\pi(B,\tau)$, and the right side uses
the ordinary exchange slopes. Their equality is the quantum mixed
cancellation in either orientation.

Take $\tau=(I+Y)/2$ and $z=(-\Lambda(\tau),\tau)\in\ker\pi$.
Then $\mathcal D_X\tau=Z$ and
\[
          \pi Lz=\Lambda(Z)=P_+-P_-\ne0 .
\]
Equivalently the two normalized states $(0,\tau)$ and
$(\Lambda(\tau),0)$ have identical product tables and different
velocities. This precludes \eqref{eq:hamiltonian} at any scale.

On an extension a crossing mark is lost at the first positive
time and never recreated by this contact. Subsequent contacts on
the same sites compose by the unitary group law. In particular,
with a mark on $13$ and a contact on $12$, the probability of
the mark is one at time zero and zero for every positive time.
There is no generator on the full triple at zero. The example
uses the row formulation of the mixed test and does not assume
an additive triple generator.
\end{proof}

\section{Conclusion}
A measured interaction with one nonzero two-body term can suffice
to identify the elementary field, provided the endpoint velocities
and the four comparisons satisfy Theorem~\ref{thm:field}.
The five-level family shows that even a fixed potential and a
fixed first-order product response allow unbounded negative
curvature. With spanning calibration, the same conversion factor
applies across the family. The state images at every width follow
by limits of rescaled events on the pair. Using the actual
dynamics on all inputs requires a further argument, supplied
here by continuity as a semigroup with one spectator.
Proposition~\ref{ex:jump} separates these conclusions.
Example~\ref{ex:swap} also shows that unitary motion of every
product table can coexist with distinct states giving that table.

\appendix
\section{A scalar test using a preliminary pulse}\label{sec:pulse}

With spanning slices, a weaker input test suffices for the field
and curvature alone. For a neighbour on the first site write
the residual in \eqref{eq:rates} as
\[
      r_b=(a_b\otimes u)\pi L+
                \sum_\nu (f_\nu D_b^M\otimes g_\nu)\pi .
\]
Use the exchanged definition for the second site. Different
neighbours may supply different rows. On the product space put
\begin{equation}\label{eq:pulse}
  d_b(X)=\left.\frac{d}{ds}\right|_{0+}r_b T_s i(X)
                                - r_b i(A_0 X).
\end{equation}
Both terms are obtained from spanning product preparations using
the measured $A_0=R'(0)$. Signed combinations, including those
for $A_0X$, are taken on the data.

\begin{proposition}[Restricted comparison]\label{prop:pulse}
Assume the isolated conditions for the selected bond and its
energy \eqref{eq:potential}. On each port choose slices whose
restrictions to $W$ form a basis of $W^*$. Denote their dual
vectors in $W$ by $w_i$ on the first port and $v_j$ on the
second, and the associated combinations \eqref{eq:pulse} by
$d_i,\widetilde d_j$. If
\begin{equation}\label{eq:scalar}
 \Delta_{\rm obs}=-\sum_i d_i(w_i\otimes\omega)
                  -\sum_j\widetilde d_j(\omega\otimes v_j)=0,
\end{equation}
then the elementary wire is complex and $\ell''(0)=0$.
In particular it suffices that every tested $r_bT_s i(X)$ vanish
in value and first derivative at zero for spanning product
preparations. No spectator continuity is needed.
\end{proposition}

\begin{proof}
In \eqref{eq:pulse} the difference is
$r_b(Li-iA_0)X$. Since $\pi(Li-iA_0)=0$, the neighbour's
slope term drops out. Thus
\begin{equation}\label{eq:pulserow}
    d_b=(a_b\otimes u)(F_2-A_0^2).
\end{equation}
The mass row kills $F_2-A_0^2$. Projecting onto
$W\otimes\R e$ in the Jordan trace metric is therefore the
same on its range as taking the first marginal and tensoring
with $\omega=e/r$. Taking the trace in the dual bases and
adding the other port gives
\[
 \Delta_{\rm obs}=-\Tr_{\mathcal L}(F_2-A_0^2),\qquad
 \mathcal L=(W\otimes\R e)\oplus(\R e\otimes W).
\]
Here the subscript denotes the trace of the orthogonal
compression. This proves independence of the chosen slice
bases. In particular the scalar cancels the neighbour's
dynamical contribution. Its vanishing is a diagnostic of the
selected contact and cannot by itself certify energy conservation.
The sufficient tests make both terms of
\eqref{eq:pulse} zero by linearity.

\emph{The comparison at equality.}
We give the needed part of the comparison of losses
\cite[Theorem~5]{replace} in the present notation. That result
concerns general isolated contacts. Its input here is the
trace computed from the overlap experiment in
\eqref{eq:pulse}--\eqref{eq:pulserow}.

Let $\delta$ be the Peirce pair dimension, $\beta=\delta r/2$,
$n=r+\delta r(r-1)/2$, and $T=n+\beta=r(1+\beta)$. In
\eqref{eq:form} let $S_0$ and $M$ be the sums of the squared
Frobenius norms of $H_j,K_j$ for $j=0$ and $j\ge1$, respectively.
Put $D=\|S\|_F^2$. We have $M>0$. For traceless $s$ the frame
eigenvalues $s_i,(s_i+s_j)/2$ of $J_s$ give trace zero and
$\|J_s\|_F^2=(n/r-\beta/2)\|s\|^2$. The skew terms in the
expansion are orthogonal and the symmetric $S$ kills $\mathcal L$.
Using $J_s(e/\sqrt r)=s/\sqrt r$ there yields
\begin{equation}\label{eq:twotraces}
 (-\Tr A_0^2,-\Tr_{\mathcal L} A_0^2)
  =\big(nS_0+(n/r-\beta/2)M-D,\ S_0+M/r\big).
\end{equation}

Take independent uniform primitive idempotents $p,q$ under
$K_{\rm loc}$. Write $\Pi_p$ for projection onto $V_{1/2}(p)$.
The invariant first moment is $\omega$, and by irreducibility on
$W$ the two symmetric averages below are scalar there. Taking traces
using $\|p\|=1$ and $\rank\Pi_p=\delta(r-1)$ gives
\[
 \E pp^{\mathsf T}=\tfrac1r\operatorname{proj}_{\R e}
              +\tfrac1T\operatorname{proj}_W,\qquad
 \E\Pi_p=\tfrac{2\beta}{T}\operatorname{proj}_W .
\]
Write $p_0=p,p_1=e-p$ and define $q_j$ in the same way.
Set $c_{ij}=\langle p_i\otimes q_j,F_2(p\otimes q)\rangle$,
$a=\E(c_{10}+c_{01})$ and $b=\E c_{11}$. The $c_{ij}$ sum to
zero, and each except $c_{00}$ is nonnegative at a product
probability minimum. Tensoring
$\E[(np-\beta p_1)p^{\mathsf T}]=I$ with its counterpart for $q$
and eliminating $c_{00}$ gives the full trace below. For the local
trace use $\E(c_{10}+c_{11})=-\E\langle p\otimes e,
F_2(p\otimes\omega)\rangle$, its exchange and mass conservation.
\begin{equation}\label{eq:secondtraces}
 (-\Tr F_2,-\Tr_{\mathcal L}F_2)
       =\big(nT a+(n-\beta)T b,\ T(a+2b)\big).
\end{equation}

\emph{Two conditional bounds.}
For a twice differentiable curve $x(t)\in C$ through
$x(0)=\mu p$, $\mu>0$, positive for either sign of $t$,
\[
      \mu\langle e-p,x''(0)\rangle\ge\|\Pi_p x'(0)\|^2 .
\]
Indeed for a frame member $c$ orthogonal to $p$ and unit
$v\in V_{pc}$ the Peirce rules give a primitive idempotent
$c_\theta=\cos^2\theta\,c+\sin^2\theta\,p+
\sqrt2\sin\theta\cos\theta\,v$. Positivity against $c_{\alpha t}$
requires
$\langle c,x''(0)\rangle/2+\sqrt2\alpha\langle v,x'(0)\rangle+
\mu\alpha^2\ge0$ for every real $\alpha$.
Take the discriminant bound, maximize over $v$ in this
space, then sum over $c$.

Apply this to the first conditional output of $R(t)(p\otimes q)$
with second row $q$. Here $\mu=1$ and the projected tangent
is $H_0p+\sum_j\langle s_j,q\rangle H_jp$.
Using the moments above and adding the exchanged bound gives
$T^2a\ge TS_0+M$. For the other estimate view
$Z=(\Pi_p\otimes\Pi_q)A_0(p\otimes q)$ as a map from the
second tangent space to the first. Test the second output with
$c_\theta$ at $q$, $v\in V_{qc}$. Now $\mu=\sin^2\theta$ and
the projected tangent equals
$\sqrt2\sin\theta\cos\theta\,Zv+O(\sin^2\theta)$ by
$J_s q=\langle s,q\rangle q+\Pi_q s/2$.
Taking $\theta\downarrow0$ and maximizing separately for each $c$
gives
\[
 c_{11}\ge2\sum_{c\ne q}\|Z|_{V_{qc}}\|_{\rm op}^2
             \ge(2/\delta)\|Z\|_F^2 .
\]
When $\rank Z\le1$ the middle term is $2\|Z\|_F^2$.
For any derivation $H$, the identities
$\E\|Hp\|^2=\|H\|_F^2/T$ and
$\E\langle Hp,\Pi_p s\rangle=\langle H\omega,s\rangle=0$
make the three interaction types orthogonal in mean square.
For instance $H\otimes J_s$ contributes
$\|H\|_F^2\cdot2\beta\|s\|^2/(4T^2)$.
By polarization $T^2\E\|Z\|_F^2=\beta M/2+D$.

It follows immediately for $\delta=1,2$ that
\begin{equation}\label{eq:double}
  T^2 b\ \ge\
    \begin{cases}
         \beta M/2+D &(\delta=2),\\
         \beta M+2D &(\delta\ne2).
    \end{cases}
\end{equation}
For $\delta>2$ the second bound needs a representation argument.
Compress as in Lemma~\ref{lem:aux}. Since $PLi=L_Ui$, the
product-positive path $\pi e^{-t L_U}P e^{tL}i$ has zero first
derivative and second derivative $F_2-\pi L_U^2i$. The double
change $c_{11}$ for this path is nonnegative. Hence the original
$b$ is at least the corresponding compressed value.

On the span of all compact conjugates of $L_U$, each generator
$G$ gives normalized automorphisms. The function $T^2b(G)$
formed using $\pi G^2i$ is a nonnegative invariant quadratic form.
Indeed conjugation by a lift of $k$ replaces $\pi G^ji$ by
$k(\pi G^ji)k^{-1}$ for $j=1,2$, rotating the uniform inputs
and their tests together. Its minimum over each fibre of
$G\mapsto\pi Gi$ is an invariant quadratic form on the image.
To see this, express the original form as $\|BG\|^2$ and project
off the image under $B$ of the kernel of the fibre map.

By Lemma~\ref{lem:types}, splitting $\mathfrak k$ into its simple
ideals makes the five summands in \eqref{eq:form} a sum of
inequivalent absolutely irreducible modules for the two rotation
groups. The image is a sum of entire such modules. Thus the
minimum form has no cross terms and is scalar on each module
relative to the coefficient norm. Test a simple tensor on each
interaction module present. Every preimage has the same $Z$ of
rank at most one. The stronger bound above gives coefficient at
least $\beta$ on the two types contributing to $M$ and at least
$2$ on the type contributing to $D$. The local contributions are
nonnegative. This proves \eqref{eq:double} after removing the
compression.

Finally $\Delta_{\rm obs}=0$ requires
$T^2(a+2b)=TS_0+(1+\beta)M$ by
\eqref{eq:twotraces} and \eqref{eq:secondtraces}.
Since $M>0$, the bounds force $\delta=2$, the complex case,
$D=0$, $T^2a=TS_0+M$ and $T^2 b=\beta M/2$.
Substitution gives $\Tr F_2=\Tr A_0^2$, as required.
\end{proof}

The scalar test only probes a trace. It does not establish
\eqref{eq:rates} on arbitrary pair inputs. In the stronger
sufficient test with each $r_b i=0$, a mixed energy term is
automatic for mass-preserving neighbouring evolutions. Indeed,
if $\widehat H=f\otimes u+u\otimes g$, then
$a_b D_y=-fD_b^M$ for all normalized $y$, since $uD_b^M=0$.
Spanning would make $D_y$ independent of $y$, and the other
port gives the same contradiction to setting dependence.

\Needspace{11\baselineskip}
\section*{Verification and disclosure}
\paragraph{Reproducibility.}
The commented Python block between the markers \texttt{BEGIN CHECKS}
and \texttt{END CHECKS} after the document end in the source can be
run with Python~3 and SymPy after stripping the leading comment
prefixes. It checks the four endpoint choices and four sign pairs
for symbolic $\kappa$, the energy-slice ranks, Lie generation,
the curvature, exchange slices in orders two and three, and the
two-level identities with an extra level. It also checks the
decoding and mixed rows of Proposition~\ref{ex:jump} and tests
the pulse identity on nonorthogonal coordinates. The proofs
are independent of the computations.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical arguments, examples,
literature searches, drafting, verification code and \LaTeX{} preparation.

\clearpage
\begingroup
\small\raggedright
\fontsize{9.7}{11.5}\selectfont

\endgroup
\end{document}